\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array,tabularx,multirow}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,backgrounds,shapes.geometric,fit,patterns}
\usepackage{needspace}
\usepackage{placeins}
\usepackage[noadjust]{cite}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\definecolor{ink}{RGB}{40,40,40}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={A Riemann Hypothesis Inside OpenAI's BSD Rank Proof: Arithmetic Tensor Geometry and the Passage from Primes to Zeros},pdfauthor={Tokuhiro Eto},
  pdfsubject={Birch and Swinnerton-Dyer rank conjecture, Riemann hypothesis, arithmetic tensor geometry}}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefformat{section}{#2\S#1#3}\crefformat{subsection}{#2\S#1#3}
\Crefformat{section}{#2\S#1#3}\Crefformat{subsection}{#2\S#1#3}
\crefformat{equation}{#2(#1)#3}\Crefformat{equation}{#2(#1)#3}
\crefrangeformat{section}{#3\S\S#1#4--#5#2#6}
\crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\pM}{\preceq_{M}}
\newcommand{\pA}{\preceq_{\mathrm{A}}}
\newcommand{\excess}{\operatorname{exc}}
\newcommand{\GR}{\Gamma_{\R}}
\newcommand{\GC}{\Gamma_{\C}}

\newcommand{\BSDp}{\cite{OAI-BSD}}
\newcommand{\RHE}{\cite{OAI-RHE}}
\newcommand{\Sha}{\cite{OAI-SHA}}
\newcommand{\ERH}{\cite{OAI-ERH}}

\newcommand{\ITK}{\cite{Eto-ITK}}
\newcommand{\Eone}{E_{1}}
\newcommand{\Efive}{E_{5}}
\newcommand{\term}[1]{\emph{#1}}

\begin{document}
\sloppy
\makeatletter
\def\@settitle{\begin{center}\baselineskip14\p@\relax\bfseries\@title\end{center}}
\makeatother
\title[A Riemann hypothesis inside OpenAI's BSD rank proof]{{\large\MakeUppercase{A Riemann Hypothesis Inside OpenAI's BSD Rank Proof}}\\[8pt]
  {\normalfont\normalsize Arithmetic Tensor Geometry and the Passage from Primes to Zeros}}
\author{Tokuhiro Eto}
\address{INSA Lyon, Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon, Universit\'{e} Jean Monnet, ICJ UMR5208, 69622 Villeurbanne, France}
\email{eto@math.univ-lyon1.fr}

\begin{abstract}
OpenAI's formal proof of the Birch and Swinnerton-Dyer rank conjecture contains a derivation of a Riemann hypothesis for the rational numbers and for the auxiliary Galois number fields it needs. The accompanying preprints cite OpenAI's earlier proof of the extended Riemann hypothesis, whereas the Lean proof does not use the main theorems of its formalization.
This paper introduces the rank conjecture and examines the arithmetic mechanism behind this internal derivation. A budget inequality, proved for abstract bookkeeping structures, is applied to objects constructed using arithmetic tensor geometry (ATG). Together with collision savings from Frobenius congruences, Galois averaging and a coarse estimate, it yields a lower bound for a quadratic form in prime-power sums. The explicit formula transfers this bound to sums over zeros, and a test of Landau type places the zeros on the critical line.
We identify the internally defined zeta functions with their classical counterparts by a classical computation that has not been formalized in Lean. A comparison with OpenAI's earlier proofs of the extended Riemann hypothesis and the $abc$ conjecture shows a different use of ATG-type inequalities and raises questions about the axiomatic foundations of the theory. We do not claim that the Riemann hypothesis is mathematically necessary for the rank conjecture.

\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

An elliptic curve over the rational numbers may have finitely or infinitely many rational points, and before 2026 no algorithm was known that provably decides which for every curve. Birch and Swinnerton-Dyer discovered in the early 1960s that the answer seems to be written in a quite different place: in the numbers of solutions of the equation modulo the primes, assembled into an analytic function $L(E,s)$. Their conjecture, in its weak form, asserts that the number of independent rational points of infinite order, the rank, equals the order of vanishing of $L(E,s)$ at $s=1$. Nothing in the definitions explains why counting solutions prime by prime should detect global rational points.

In December 2026 OpenAI released four unrefereed preprints \BSDp, \RHE, \Sha, \cite{OAI-TATE} that claim a proof of this rank equality for every elliptic curve over $\Q$, together with a proof in the proof assistant Lean~4 \cite{OAI-LEAN} whose main theorem is the equality. The arithmetic foundation of these preprints is a theory that their authors call arithmetic tensor geometry (ATG) \cite{OAI-ATG,OAI-ADL}. The same theory underlies an earlier preprint \ERH{} which claims a proof of the Riemann hypothesis for the zeta functions of all number fields, and \RHE{} and \Sha{} quote that result as an input, through which it enters \BSDp.

The formal proof is arranged differently. It does not use the formal theorems that accompany \ERH. Instead it proves, as an intermediate step, a Riemann hypothesis of its own, for the rational numbers and for certain auxiliary Galois number fields, and then passes the resulting estimate for prime numbers to both halves of the rank equality. The Riemann hypothesis is thus not imported but produced inside the proof, in part by means of the same theory that is used for the elliptic curves.

The role of ATG in this derivation can be described from the integers. A non-zero integer divisible by many primes must be large, and ATG extends this principle to tensors: the savings that a tensor achieves at all primes are bounded, after summation, by one global size. The formal proof proves an inequality of this budget type for every abstract bookkeeping structure that satisfies certain laws, and it builds the concrete structure to which the inequality is applied with the tools of ATG. In OpenAI's earlier proofs of the extended Riemann hypothesis and of the $abc$ conjecture, an inequality of this type is one side of a contradiction. In the formal proof of the rank equality, applied to objects merged from several pieces, it supplies instead a positivity for sums over prime powers, which the explicit formula and a test of Landau type turn into the location of zeros, in a way that recalls Weil's positivity criterion~\cite{Weil-1952}. \Cref{sec:mechanism} describes the steps and the further inputs they require.

That a proof does not cite a theorem does not mean that it avoids the corresponding mathematics, and that a proof passes through the Riemann hypothesis does not mean that the Riemann hypothesis is needed; we make no claim of the second kind. Moreover, the statements below have different standing. The rank equality and the internal Riemann hypothesis were accepted by the Lean kernel in our build of the formal proof. That the internal Riemann hypothesis is the classical one follows from a classical computation, which we carry out for the definitions of the formal development but have not formalized. The description of the mechanism is our reading of the source, and the search for hidden inputs of Riemann-hypothesis strength is limited to the static checks described in \cref{app:verification}.

\FloatBarrier
\section{Rational points and prime counts}\label{sec:bsd}

\subsection{Two curves}
An elliptic curve over $\Q$ can be given by an equation
\begin{equation}\label{s2:eq:weierstrass}
E\colon\ y^2=x^3+ax+b,\qquad a,b\in\Q,\quad 4a^3+27b^2\neq0 ,
\end{equation}
where the condition on the coefficients says that the cubic on the right has distinct roots. A rational point is a solution with $x,y\in\Q$, and to these one adds a point at infinity $O$. Two curves will accompany us throughout,
\[
\Eone\colon\ y^2=x^3-x\qquad\text{and}\qquad\Efive\colon\ y^2=x^3-25x .
\]
On $\Efive$ one finds, besides the three points $(0,0)$ and $(\pm5,0)$ on the $x$-axis, the point $P=(-4,6)$, since $(-4)^3+100=36$. All numerical statements about the two curves in this paper were checked by exact computation and against the database of $L$-functions and modular forms \cite{LMFDB}.

\subsection{The group of rational points}
Rational points can be added. The line through two points of $E$ meets the curve in a third point, because substituting the line into \eqref{s2:eq:weierstrass} gives a cubic in $x$ with two known roots; if the two points are rational, so is the third root. The sum of the two points is the reflection of the third point in the $x$-axis, and the tangent line is used to add a point to itself (\cref{fig:curve}). With $O$ as zero element, the rational points form an abelian group $E(\Q)$ \cite[Ch.~III]{Silverman-2009}.

\input{figures/style}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fg,xscale=0.62,yscale=0.21]
  \draw[fgG,->] (-7,0) -- (9.2,0) node[right,text=ink] {$x$};
  \draw[fgG,->] (0,-17) -- (0,17) node[above,text=ink] {$y$};
  \draw[ink,very thick,domain=-5:0,samples=90,smooth] plot (\x,{sqrt(abs(\x*\x*\x-25*\x))});
  \draw[ink,very thick,domain=-5:0,samples=90,smooth] plot (\x,{-sqrt(abs(\x*\x*\x-25*\x))});
  \draw[ink,very thick,domain=5:8.2,samples=90,smooth] plot (\x,{sqrt(abs(\x*\x*\x-25*\x))});
  \draw[ink,very thick,domain=5:8.2,samples=90,smooth] plot (\x,{-sqrt(abs(\x*\x*\x-25*\x))});
  \draw[fgA,semithick] (-6.4,9.6) -- (8.3,-12.45);
  \draw[fgB,semithick,dashed] (6.25,-9.375) -- (6.25,9.375);
  \node[fg leg,label={[font=\small]above right:$P=(-4,6)$}] (P) at (-4,6) {};
  \node[fg leg,label={[font=\small]below left:$T=(0,0)$}] (T) at (0,0) {};
  \node[fg site,label={[font=\small,yshift=-2pt]below left:$R=\bigl(\tfrac{25}{4},-\tfrac{75}{8}\bigr)$}] (R) at (6.25,-9.375) {};
  \node[fg leg,label={[font=\small]right:$P+T=\bigl(\tfrac{25}{4},\tfrac{75}{8}\bigr)$}] (S) at (6.25,9.375) {};
  \node[fg leg,label={[font=\small]below left:$(-5,0)$}] at (-5,0) {};
  \node[fg leg,label={[font=\small]below left:$(5,0)$}] at (5,0) {};
  \node[font=\small,text=ink] at (-2.6,-14.5) {$\Efive\colon\ y^2=x^3-25x$};
\end{tikzpicture}
\caption{Addition on $\Efive$. The line through $P$ and $T$ meets the curve again in $R$, and $P+T$ is the reflection of $R$ in the $x$-axis.}
\label{fig:curve}
\end{figure}

Doubling the point $P$ on $\Efive$ gives
\[
2P=\Bigl(\frac{1681}{144},\,-\frac{62279}{1728}\Bigr),
\]
and the numerators and denominators keep growing, their number of digits roughly quadratically in $n$, as $P$ is replaced by $nP$. The point $P$ has infinite order. The curve $\Efive$ has a classical meaning: rational points with $y\neq0$ on $y^2=x^3-n^2x$ correspond to right triangles with rational sides and area $n$ \cite{Koblitz-1993}. The point $2P$ yields the triangle with sides $3/2$, $20/3$ and $41/6$, of area $5$, and $1681/144$ is the square of half its hypotenuse.

Mordell proved in 1922 that $E(\Q)$ is finitely generated \cite{Mordell-1922}, so that
\[
E(\Q)\ \cong\ \Z^{r}\oplus E(\Q)_{\mathrm{tors}}
\]
with a finite torsion group. The integer $r$ is the \term{rank} of $E$, and the curve has infinitely many rational points exactly when $r>0$. Fermat's descent shows that $\Eone$ has only the four points $O$, $(0,0)$, $(\pm1,0)$, so its rank is $0$. The group $\Efive(\Q)$ is generated by $P$ and the points of order two, and its rank is $1$. The proof of Mordell's theorem does not yield an algorithm that is guaranteed to compute the rank. Descent methods compute it whenever they terminate, and they are known to terminate when the Tate--Shafarevich group of the curve is finite, but before 2026 no algorithm was known that provably computes the rank of every curve.

\subsection{Counting modulo primes}
Information of another kind is easy to obtain. Let $p$ be an odd prime that divides neither the denominators of $a$ and $b$ nor the numerator of $4a^3+27b^2$. Then the equation \eqref{s2:eq:weierstrass} can be read modulo $p$ and defines an elliptic curve over the finite field $\F_p$, so $p$ is a prime of good reduction, and its points can be counted. Writing $N_p$ for their number, including the point at infinity, one puts $a_p=p+1-N_p$. Hasse proved that $|a_p|\le2\sqrt p$ \cite[Ch.~V]{Silverman-2009}, so $N_p$ is close to $p+1$. For instance, at $p=13$ the curve $\Eone$ has $8$ points and the curve $\Efive$ has $20$, so that $a_{13}$ equals $6$ for the first and $-6$ for the second. Each such count is a finite computation that involves one prime at a time.

The counts are assembled into the $L$-function
\begin{equation}\label{s2:eq:L}
L(E,s)=\prod_{p\nmid N}\bigl(1-a_pp^{-s}+p^{1-2s}\bigr)^{-1}\prod_{p\mid N}L_p(E,s),
\end{equation}
in which the products run over primes $p$, $N$ is the conductor, and the finitely many factors $L_p$ at the primes of bad reduction are explicit. Hasse's bound gives convergence for $\Re s>3/2$. By the modularity theorem \cite{Wiles-1995,TW-1995,BCDT-2001}, $L(E,s)$ extends to an entire function with a functional equation relating $s$ and $2-s$, whose centre is $s=1$.

Setting $s=1$ in one factor of \eqref{s2:eq:L}, without regard to convergence, gives $p/N_p$. If $E$ has many rational points, their reductions should make $N_p$ larger than $p$ on average and the product of the $p/N_p$ should tend to zero. Birch and Swinnerton-Dyer computed the partial products of $N_p/p$ over $p\le X$ and observed that they seem to grow like a constant times $(\log X)^r$, where $r$ is the rank \cite{BSD-1963,BSD-1965}. \Cref{fig:products} repeats their experiment for our two curves. In the range computed, the product for $\Eone$ stays near $2$, while that for $\Efive$ drifts upward with large fluctuations. A finite computation of this kind is consistent with the heuristic but proves nothing about the asymptotic behaviour.

\input{figures/style}
\pgfplotstableread{
logX E1 E5
2.3026 2.4381 1.5238
2.3979 2.6597 1.6623
2.5649 1.6368 2.5574
2.6391 1.6368 2.5574
2.7726 1.6368 2.5574
2.8904 1.5405 3.0088
2.9957 1.6216 3.1671
3.0910 1.6216 3.1671
3.2189 1.6921 3.3048
3.3322 1.6921 3.3048
3.4657 2.4092 4.7054
3.5553 2.4092 4.7054
3.6889 2.6045 4.5782
3.8067 2.0801 3.6564
3.9120 2.1243 3.7341
4.0254 1.6033 4.7910
4.1431 1.9244 5.7508
4.2627 1.9807 5.9188
4.3694 2.1981 5.5832
4.4886 1.9996 5.0791
4.6052 1.6492 6.0739
4.7185 1.6513 6.0817
4.8363 1.8705 5.3820
4.9488 2.2345 4.6613
5.0626 1.7784 4.9102
5.1818 2.0810 4.2517
5.2983 2.5559 4.4288
5.4116 2.5796 4.4697
5.5255 2.2985 4.9784
5.6419 2.6255 5.0732
5.7557 2.7315 4.9392
5.8721 2.2781 6.3825
5.9865 2.1967 8.0333
6.1026 1.9348 8.2784
6.2166 1.6950 8.7168
6.3315 1.8326 10.8017
6.4473 2.1144 8.5038
6.5624 2.4088 7.7577
6.6771 2.2787 7.4271
6.7923 1.9624 7.5520
6.9078 2.2397 8.3717
7.0229 2.2948 8.4836
7.1381 2.1407 8.8884
7.2535 2.4053 9.3088
7.3683 2.1821 9.0671
7.4832 2.3299 7.6594
7.5984 2.3433 6.4767
7.7138 2.2658 7.7783
7.8288 1.9998 7.4221
7.9438 1.8430 7.9634
8.0590 2.0727 7.6509
8.1741 2.2670 8.2350
8.2893 2.0428 9.5842
8.4045 2.0217 9.8894
8.5196 2.0646 9.2682
8.6346 2.2189 9.7619
8.7499 2.4442 12.5474
8.8649 2.2261 10.5287
8.9800 2.1654 10.5284
9.0953 2.4995 10.6462
9.2103 2.2915 9.4397
9.3255 2.1401 11.1617
9.4406 1.9027 10.6483
9.5557 2.0086 11.5166
9.6709 2.0415 11.7949
9.7860 2.0830 12.2126
9.9011 2.3407 11.5639
10.0162 2.1296 12.6241
10.1314 2.3363 11.6673
10.2465 1.9181 12.2222
10.3616 2.1056 13.5735
10.4768 2.2298 13.6846
10.5919 2.3543 12.3821
10.7070 2.2243 10.6916
10.8222 2.3114 10.9283
10.9373 2.2904 12.1984
11.0524 2.0402 11.3937
11.1675 2.1353 11.8790
11.2827 2.0331 13.1623
11.3978 2.0867 10.6268
11.5129 2.0387 10.7512
}\productsdata
\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.78\textwidth, height=5.6cm,
  xmin=2.2, xmax=11.6, ymin=0, ymax=15,
  xtick={2.3026,4.6052,6.9078,9.2103,11.5129},
  xticklabels={$10$,$10^2$,$10^3$,$10^4$,$10^5$},
  xlabel={$X$ (logarithmic scale)},
  ylabel={$\prod_{p\le X}N_p/p$},
  tick label style={font=\footnotesize}, label style={font=\footnotesize},
  axis lines=left, axis line style={ink},
  every axis plot/.append style={line join=round},
  clip=false]
  \addplot[ink, thick] table[x=logX, y=E5] {\productsdata}
    node[pos=1, right, font=\footnotesize] {$\Efive$, rank $1$};
  \addplot[ink, thick, dashed] table[x=logX, y=E1] {\productsdata}
    node[pos=1, right, font=\footnotesize] {$\Eone$, rank $0$};
\end{axis}
\end{tikzpicture}
\caption{Partial products of $N_p/p$ over the odd primes $p\le X$ of good reduction.}
\label{fig:products}
\end{figure}

\subsection{The order of vanishing}
The precise statement replaces the divergent product by the Taylor expansion of $L(E,s)$ at the centre. For the two curves,
\[
L(\Eone,s)=0.655\ldots+O(s-1),\qquad L(\Efive,s)=2.227\ldots\,(s-1)+O\bigl((s-1)^2\bigr).
\]
The first function does not vanish at $s=1$; the second vanishes to order exactly one, its value at the centre being forced to be zero by the sign of the functional equation \cite{LMFDB}. In general $\ord_{s=1}L(E,s)$ denotes the exponent of the first non-zero term of the expansion.

\begin{conjecture}[Birch and Swinnerton-Dyer, rank equality]
For every elliptic curve $E$ over $\Q$,
\begin{equation}\label{s1:eq:bsd}
\rank E(\Q)=\ord_{s=1}L(E,s).
\end{equation}
\end{conjecture}

For $\Eone$ both sides are $0$, and for $\Efive$ both are $1$. The left side is global and algebraic, and before 2026 it was not known to be computable in general; the right side is built from local counts alone. That $r$ independent points make $L(E,s)$ vanish to order at least $r$ is plausible from the heuristic above. The converse, that a zero of order $r$ forces the existence of $r$ independent rational points, although the counts modulo $p$ say nothing about where the points are, has always been regarded as the harder half. If the rank equality holds, the rank becomes computable, since a search for independent points bounds it from below and a rigorous evaluation of the derivatives of $L(E,s)$ at $s=1$ bounds it from above, and the two bounds eventually meet. Before 2026 the equality was known when the order of vanishing is at most one, by the work of Gross and Zagier \cite{GZ-1986} and of Kolyvagin \cite{Kolyvagin-1990} combined with modularity.

The full conjecture predicts in addition the leading coefficient of the expansion, in terms of the period, the regulator, the Tamagawa numbers, the torsion and the order of the Tate--Shafarevich group \cite{Tate-1974}. The formal theorem studied here is the rank equality \eqref{s1:eq:bsd} only, and according to \BSDp{} the leading coefficient is in general not determined by its method.

\FloatBarrier
\section{The role of the Riemann hypothesis}\label{sec:map}

\subsection{Four statements}
The Riemann zeta function $\zeta(s)=\sum_{n\ge1}n^{-s}=\prod_p(1-p^{-s})^{-1}$, the product running over all primes and both sides converging for $\Re s>1$, extends to the plane with a single pole at $s=1$. Its zeros in the \term{critical strip} $0<\Re s<1$ are the non-trivial zeros, and the Riemann hypothesis asserts that they lie on the \term{critical line} $\Re s=\tfrac12$. For a number field $K$, the Dedekind zeta function $\zeta_K$ is defined in the same way with the non-zero ideals of the ring of integers in place of the positive integers, and the extended Riemann hypothesis makes the same assertion for every $\zeta_K$; it contains the Riemann hypothesis as the case $K=\Q$. The function $L(E,s)$ has a critical strip centred on $\Re s=1$ and a Riemann hypothesis of its own. \Cref{tab:four} sets these three statements beside the rank equality.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Function & Assertion\\
\midrule
Riemann hypothesis & $\zeta(s)$ & non-trivial zeros satisfy $\Re s=\tfrac12$\\
Extended Riemann hypothesis & $\zeta_K(s)$ for all number fields $K$ & non-trivial zeros satisfy $\Re s=\tfrac12$\\
Riemann hypothesis for $E$ & $L(E,s)$ & zeros in $\tfrac12<\Re s<\tfrac32$ satisfy $\Re s=1$\\
Rank equality & $L(E,s)$ at $s=1$ & order of the zero equals $\rank E(\Q)$\\
\bottomrule
\end{tabular}
\vspace{0.3em}
\caption{Four statements about zeros.}
\label{tab:four}
\end{table}

The first three statements concern where zeros lie, and the fourth concerns the multiplicity of a single one. They are linked in the OpenAI preprints by use, not by logical form: the extended Riemann hypothesis \ERH{} is an input to the proof of the Riemann hypothesis for elliptic curves \RHE, and both enter the proof of the rank equality \BSDp. In the formal proof the first link takes a different form, and that form is the subject of this paper: the formal proof derives the Riemann hypothesis for $\Q$ and for the auxiliary Galois fields it needs, without using the formal theorems of \ERH, and passes the resulting estimate for primes to the rank equality.

\subsection{Primes and zeros}
Zeros and primes are linked by the explicit formula. In its simplest form it reads
\begin{equation}\label{s3:eq:explicit}
\sum_{p^k\le y}\log p\ =\ y-\sum_{\rho}\frac{y^{\rho}}{\rho}+\text{(lower-order terms)},
\end{equation}
where the sum on the left runs over all prime powers $p^k\le y$ with $k\ge1$, and the sum on the right over the non-trivial zeros $\rho$ of $\zeta$, counted with multiplicity and taken in order of increasing $|\operatorname{Im}\rho|$ \cite[\S17]{Davenport-2000}. Each zero contributes an oscillation of size $y^{\Re\rho}$ to the count of primes. If all zeros lie on the critical line the oscillations are of size about $\sqrt y$, and conversely. The formal proof uses this in the following form. Let $\theta(y)$ denote the sum of $\log p$ over the primes $p\le y$. We call \term{effective prime number theorem} the statement that there is a constant $C$ with
\begin{equation}\label{s3:eq:pnt}
\bigl|\theta(y)-y\bigr|\ \le\ C\sqrt y\,(1+\log y)^2\qquad\text{for all }y\ge1 .
\end{equation}
It is a two-sided bound, and it is equivalent to the Riemann hypothesis. The Riemann hypothesis implies \eqref{s3:eq:pnt} by von Koch's theorem \cite{vonKoch-1901} together with the bound $\psi(y)-\theta(y)=O(\sqrt y)$, where $\psi(y)$ denotes the left side of \eqref{s3:eq:explicit}. Conversely, \eqref{s3:eq:pnt} gives $\theta(y)=y+O(y^{1/2+\varepsilon})$ for every $\varepsilon>0$, and then partial summation continues $\zeta'(s)/\zeta(s)+1/(s-1)$ holomorphically to $\Re s>\tfrac12$, so that $\zeta$ has no zeros there; by the functional equation it has none in $0<\Re s<\tfrac12$ either. The prime number theorem itself, $\theta(y)\sim y$, follows from the non-vanishing of $\zeta$ on the line $\Re s=1$ and carries no information on zeros inside the strip.

For an elliptic curve there is an explicit formula of the same shape, in which the primes are weighted by the numbers $a_p$. A zero of order $r$ at the centre contributes a term proportional to $r$ that does not oscillate. This is why the bias of the counts $N_p$ in \cref{fig:products} reflects the rank, and why averages of $a_p$ over primes can carry the order of vanishing, provided that all other contributions are controlled. In \RHE{} and \BSDp, the arguments run over auxiliary number fields, in \BSDp{} for instance fields generated by points of finite order of the curve, and the sums that arise also contain terms in which every prime of such a field is counted with weight $\log p$. In our reading, these terms would swamp the contribution of the rank unless they were known with an error of square-root size, that is, unless the Riemann hypothesis were available for the auxiliary fields.

\subsection{The two directions of the rank equality}
The preprint \BSDp{} proves the two inequalities separately. We summarize its own sketch \cite[Sketch of the proof]{OAI-BSD}, which we have not verified. Both arguments transfer to number fields the following fact from intersection theory: on a surface, sections of a line bundle restricted to two curves agree at the intersection points, so prescribing both restrictions costs one linear condition per intersection point, and for the diagonal and the graph of Frobenius the number of intersection points is the number of points over a finite field.

For the inequality $\rank E(\Q)\le\ord_{s=1}L(E,s)$, let $P_1,\dots,P_m$ be independent rational points. Translation by these points moves vanishing conditions imposed on sections of a line bundle on $E$, and changes the arithmetic height of the subspaces of sections that satisfy them. Comparing the conditions at the various primes with global sections bounds the possible decrease of height by $m+\mathcal Q$, where the correction $\mathcal Q$ is a sum over prime powers that accounts for conditions agreeing modulo a prime. A second argument, based on the canonical height pairing, shows that the decrease is at least $2m$. Hence $\mathcal Q\ge m$ in the limit, and the explicit formula for $L(E,s)$ identifies the average of $\mathcal Q$ with the order of vanishing.

For the converse inequality, suppose that $L(E,s)$ vanishes to order $r$ at $s=1$. Imposing vanishing conditions along the diagonal and along graphs of Frobenius, and varying their orders in proportion to a parameter $t$, the preprint shows that the loss of dimension of the space of sections is a quadratic form in the orders whose leading term tends to $rt^2$. Cross terms between several such variations give Gram matrices, whose ranks produce $r$ orthogonal directions; from each direction a rational point of $E$ is recovered, and orthogonality shows that the points are independent. Along the way the preprint uses constructions and lemmas of \Sha{}, such as its packing theorem, but not the finiteness of the Tate--Shafarevich group, which \BSDp{} states explicitly is not used.

Both arguments need sums over prime powers, over $\Q$ and over auxiliary fields, with errors of square-root size. Producing that analytic input, rather than the geometry of the two directions, is the part of the proof studied in this paper.

\subsection{An internal Riemann hypothesis}
In the preprints the input is imported: \RHE{} cites the extended Riemann hypothesis from \ERH{} and uses it for $\Q$ and for auxiliary fields, \Sha{} applies it to auxiliary fields as well, and \BSDp{} uses an estimate of the form $x+O(x^{2/3})$ for sums over primes, which it takes from \RHE. One might expect the formal proof to invoke the formal theorems of \ERH. It does not; none of them occurs among the constants on which its main theorem depends (\cref{app:verification}).

The formal proof defines its own zeta functions. For a number field $K$ it constructs, by the method of theta integrals that goes back to Riemann and Hecke, a measure on the real line and a positive constant $\mathrm{pole}_K$, and it sets
\begin{equation}\label{s3:eq:xi}
\xi_K(s)=\mathrm{pole}_K+s(s-1)\bigl(\mathrm{ray}_K(s)+\mathrm{ray}_K(1-s)\bigr),
\end{equation}
where $\mathrm{ray}_K$ is the Laplace transform of that measure on the positive half-line. This is an entire function symmetric under $s\mapsto1-s$. The \term{internal Riemann hypothesis} for $K$ is the statement that all zeros of $\xi_K$ have real part $\tfrac12$. Nothing in the definition mentions $\zeta_K$; that $\xi_K$ is, up to factors without zeros in the strip, the classical completed zeta function is shown in \cref{sec:zeta}.

The formal proof then proceeds in three stages (\cref{fig:map}). First, it constructs a coarse estimate for the arithmetic objects of \cref{sec:mechanism}, correct up to a logarithmic factor. Second, from that estimate and an inequality of the budget type basic to ATG, applied to a structure built with the tools of ATG, it derives the internal Riemann hypothesis for $\Q$ and for the Galois fields it needs, among them fields containing $\Q(i)$. Third, it uses the Riemann hypothesis just obtained to prove a sharp estimate for the same objects and the effective prime number theorem \eqref{s3:eq:pnt}, which it passes to both directions of the rank equality. The Riemann hypothesis is thus derived before the sharp estimate that depends on it. Compared with \RHE{} the order is reversed: there the sharp estimate comes from the extended Riemann hypothesis, here the Riemann hypothesis comes first.

\input{figures/style}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fg,
  b/.style={fg box,text width=4.3cm,minimum height=9mm},
  rh/.style={b,fill=fgFill,very thick},
  hd/.style={font=\small\bfseries,text=ink},
  side/.style={font=\footnotesize\itshape,text=ink},
  node distance=6mm]
  \node[hd] (h1) at (0,0) {Preprints};
  \node[rh,below=4mm of h1] (l1) {extended Riemann hypothesis};
  \node[side,left=2mm of l1,align=right] {imported\\ from \cite{OAI-ERH}};
  \node[b,below=of l1] (l2) {sharp estimates for prime sums};
  \node[b,below=of l2] (l3) {the two inequalities};
  \node[b,below=of l3] (l4) {rank equality};
  \draw[fg proved] (l1) -- (l2); \draw[fg proved] (l2) -- (l3); \draw[fg proved] (l3) -- (l4);
  \node[hd] (h2) at (6.6,0) {Formal proof};
  \node[b,below=4mm of h2] (r0) {coarse estimate and\\ the budget inequality};
  \node[rh,below=of r0] (r1) {Riemann hypothesis\\ for $\Q$ and Galois fields $K$};
  \node[side,right=2mm of r1,align=left] {derived\\ inside};
  \node[b,below=of r1] (r2) {sharp estimate and\\ effective prime number theorem};
  \node[b,below=of r2] (r3) {the two inequalities};
  \node[b,below=of r3] (r4) {rank equality};
  \draw[fg proved] (r0) -- (r1); \draw[fg proved] (r1) -- (r2); \draw[fg proved] (r2) -- (r3); \draw[fg proved] (r3) -- (r4);
\end{tikzpicture}
\caption{Where the Riemann hypothesis sits. An arrow from one box to the next means that the first is used in proving the second; it does not mean that the first suffices.}
\label{fig:map}
\end{figure}

\FloatBarrier
\section{Divisibility, size and tensor geometry}\label{sec:atg}

\subsection{Divisibility is paid for by size}
A non-zero integer divisible by $m$ has absolute value at least $m$. If a non-zero integer $n$ is divisible by $p^{k_p}$ for each prime $p$ in a finite set $S$, applying this to the product of these prime powers gives
\begin{equation}\label{s4:eq:product}
\sum_{p\in S}k_p\log p\ \le\ \log|n| .
\end{equation}
The left side adds local requirements, one for each prime, and the right side is one global quantity. The inequality is half of the product formula $\prod_v|n|_v=1$ over all places of $\Q$. It is also the classical source of upper bounds for primes: Chebyshev bounded the number of primes in an interval by observing that a binomial coefficient of known size is divisible by all of them.

To reach estimates as strong as the Riemann hypothesis by such an argument, one would need integers that are more divisible than their size seems to allow. Powers do not help: replacing $n$ by $n^m$ multiplies both sides of \eqref{s4:eq:product} by $m$. The preprint \ERH{} makes this point at the outset \cite[\S1.2]{OAI-ERH}, and arithmetic tensor geometry is its answer.

\subsection{Placed tensors and geometric functionals}
ATG replaces the integer by a tensor and gives the indices of the tensor a position in the plane. Let $V$ be a finite set, whose elements are called legs, and choose for each leg $v$ a finite alphabet $X_v$. A tensor is a function $T\colon\prod_{v\in V}X_v\to\Q$, that is, an array of rational numbers with one index for each leg; it is integral if its entries are integers. A placement is a map $y\colon V\to\R^2$, and a placed tensor is a pair $(T;y)$ \cite[Defs.~2.1 and~2.3]{Eto-ITK}. The placement is extra data, chosen independently of the entries, and two legs may be placed at the same point.

A geometric functional assigns a real number $F(T;y)$ to every non-zero placed tensor. It measures the structure of $T$, how much correlation the tensor carries between its legs, and the placement determines over which distances that correlation is counted. The theory fixes a few laws \cite[Def.~3.1 and \S3.2]{Eto-ITK}, \cite{OAI-ATG}, and the following are the ones needed here. Write $S\le T$ if $S=(\bigotimes_vA_v)T$ for matrices $A_v$ acting on the individual legs, so that $S$ is obtained from $T$ by local linear maps. Then $F(S;y)\le F(T;y)$ whenever $S\le T$ and $S\neq0$; the value is additive under the leg-wise tensor product, $F(S\otimes T;y)=F(S;y)+F(T;y)$; and $F(cT;y)=F(T;y)$ for every non-zero rational $c$, so that $F$ does not see the size of the entries. Distances enter through the wire normalization: the identity matrix of size $d$, with its two legs placed at $p$ and $q$, has the value $|p-q|\log d$. For matrices this forces $F(M;y)=|p-q|\log\rank M$ \cite[Thm.~3.12]{Eto-ITK}.

The laws determine the value of one tensor at every placement. Let $\langle q\rangle$ be the tensor that equals $1$ when all legs carry the same label $i\in\{1,\dots,q\}$ and $0$ otherwise, a label shared by all legs. By the mean-width law,
\begin{equation}\label{s4:eq:meanwidth}
F(\langle q\rangle;y)=w(y)\log q,
\end{equation}
where $w(y)$ is the mean width of the set of sites, which for a finite set in the plane equals half the perimeter of its convex hull \cite[Def.~2.11 and Thm.~3.4]{Eto-ITK}. \Cref{fig:geometry} shows what this means for three legs. On three collinear points at spacing $1$ the convex hull is a segment of length $2$, and the value is $2\log q$. On an equilateral triangle of side $1$ the value is $\tfrac32\log q$, while three independent wires of dimension $q$ along the sides would cost $3\log q$ \cite[\S5.1]{Eto-ITK}. The coefficients are the same in both cases, and only the geometry of the sites differs.

\input{figures/style}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fg,x=1.45cm,y=1.45cm,
  lab/.style={font=\footnotesize,text=ink,align=center},
  hull/.style={fill=fgA!12,draw=fgA,line width=0.9pt}]
  \begin{scope}
    \draw[fgA,line width=3pt,opacity=0.25] (0,0) -- (2,0);
    \foreach \x in {0,1,2} \node[fg leg,label={[lab]above:$i$}] at (\x,0) {};
    \draw[fgG,|-|] (0,-0.25) -- node[below,lab] {$1$} (1,-0.25);
    \draw[fgG,|-|] (1,-0.25) -- node[below,lab] {$1$} (2,-0.25);
    \node[lab] at (1,0.75) {$\langle q\rangle$ on a line};
    \node[lab] at (1,-0.95) {$w=2$\\ $F=2\log q$};
    \node[fg panel] at (-0.35,0.8) {(a)};
  \end{scope}
  \begin{scope}[xshift=4.3cm]
    \fill[fgA!12] (0,0) -- (1,0) -- (0.5,0.866) -- cycle;
    \node[fg leg,label={[lab]left:$i$}] at (0,0) {};
    \node[fg leg,label={[lab]right:$i$}] at (1,0) {};
    \node[fg leg,label={[lab]above:$i$}] at (0.5,0.866) {};
    \node[lab] at (0.5,-0.3) {side $1$};
    \node[lab] at (0.5,-0.95) {$w=\tfrac32$\\ $F=\tfrac32\log q$};
        \node[fg panel] at (-0.35,0.8) {(b)};
  \end{scope}
  \begin{scope}[xshift=9.6cm]
    \node[lab] (m1) at (0,0.1) {$\begin{pmatrix}1&0\\0&p\end{pmatrix}$\\[2pt] rank $2$, $F=\ell\log2$};
    \node[lab] (m2) at (2.2,0.1) {$\begin{pmatrix}1&0\\0&0\end{pmatrix}$\\[2pt] rank $1$, $F=0$};
    \draw[fg proved] ([xshift=2pt]m1.east) -- node[above,lab] {mod $p$} ([xshift=-2pt]m2.west);
    \node[lab] at (1.1,-0.95) {drop $\ell\log2$ at $p$,\\ paid for by $\det=p$};
    \node[fg panel] at (-0.75,0.8) {(c)};
  \end{scope}
\end{tikzpicture}
\caption{Geometry and arithmetic of placed tensors. (a), (b) The tensor $\langle q\rangle$ with three legs, each leg carrying the same label $i\in\{1,\dots,q\}$; its value depends on the placement through the mean width $w$ of the shaded convex hull. Three wires along the sides of the triangle, a different tensor, would cost $3\log q$. (c) A matrix whose two legs are at distance $\ell$ loses rank modulo $p$; the loss is paid for by the size of its entries.}
\label{fig:geometry}
\end{figure}

\subsection{Savings modulo a prime}
The arithmetic of the theory compares the structure of an integral tensor with the structure of tensors congruent to it. Matrices show the phenomenon. Place the two legs of the integral matrix
\[
M=\begin{pmatrix}1&0\\0&p\end{pmatrix}
\]
at distance $\ell$. Over $\Q$ it has rank $2$ and value $\ell\log2$. Modulo $p$ it agrees with $\mathrm{diag}(1,0)$, which has rank $1$ and value $0$ (\cref{fig:geometry}, panel~(c)). The structure of $M$ therefore drops at the prime $p$, by $\ell\log2$. The drop has a price in size, because the rank drops modulo $p$ only if the determinant, a non-zero integer, is divisible by $p$, and a $2\times2$ integral matrix with non-zero determinant divisible by $p$ has an entry of absolute value at least $\sqrt{p/2}$. In general, if an integral matrix $X$ of rank $r$ is congruent modulo $m$ to a matrix of rank $s<r$, then $m^{r-s}$ is at most the $r$-th power of the Euclidean norm of the array of entries of $X$ \cite[Prop.~5.1]{Eto-ITK}. This is the integer inequality \eqref{s4:eq:product} with the rank in place of divisibility. For tensors with three or more legs the value is no longer a rank, the argument through minors does not extend, and analogues of this inequality require further results \cite[\S5]{Eto-ITK}. The budget inequality below is the form such a result takes in ATG.

Tensors gain over integers in two ways. The value and the logarithm of the entries both grow linearly under tensor powers, but at different primes the congruent tensors of lower value may be different, and a single tensor can be cheap at many primes at once for different reasons. The geometry adds a further degree of freedom, since the same coefficients have different values at different placements.

\subsection{The budget inequality}
The arithmetic core of ATG is an inequality that plays for placed tensors the role of \eqref{s4:eq:product}. Over a number field it reads, in the form stated in \cite[\S4.3]{OAI-ERH} on the basis of \cite[Thm.~A.1]{OAI-ADL},
\begin{equation}\label{s4:eq:budget}
\sum_{v\nmid\infty}n_v\bigl(H(T)-B_v(T)\bigr)\ \le\ \lambda\sum_{v\mid\infty}n_v\log F_v(T)
\end{equation}
for every integral tensor $T$. Here $H$ is a geometric functional, and $B_v\le H$ is a local functional at the finite place $v$, which measures the structure of $T$ as it can be seen with the arithmetic of $v$: $B_v(T)$ is the supremum of $\mathcal P(T)$ over the local functionals $\mathcal P$ at $v$ with $\mathcal P\le H+\lambda\log F_v$ \cite[\S4.3]{OAI-ERH}, local functionals being constructed in \cite[\S A]{OAI-ADL}. The difference $H(T)-B_v(T)\ge0$ is the \term{local saving} at $v$. The drop of $M$ modulo $p$ illustrates the phenomenon, but $B_v$ is not defined by a single congruence. The quantity $F_v$ measures the size of the entries at the archimedean place $v$, the $n_v$ are local degrees, and $\lambda>0$ is a scale. Over $\Q$ the finite places are the primes and there is one archimedean place. For a single integer the inequality reduces to the product formula \cite[\S2]{OAI-ERH}. We call \eqref{s4:eq:budget} and inequalities of the same shape \term{budget inequalities}: the savings obtained at all finite places, each possibly by a different local operation, are paid for by one global size.

\subsection{The role of ATG in the formal proof}
The formal proof does not apply \eqref{s4:eq:budget} directly, and its use of ATG is best described by what the theory constructs (\cref{fig:role}). Its starting point is a system of modular prices, geometric functionals that are monotone for an arithmetic preorder on tensors and that satisfy a product formula across the places, in analogy with \eqref{s4:eq:budget} (\cref{sec:zeta}). From these prices the formal proof builds a concrete bookkeeping structure, in which the arithmetic objects of \cref{sec:mechanism}, called packets, live, and it shows that this structure satisfies a list of laws. The same prices enter the construction of a coarse estimate for packets.

\input{figures/style}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[fg,
  b/.style={fg box,text width=3.3cm,minimum height=9mm},
  atg/.style={b,fill=fgA!10},
  thm/.style={b,double,double distance=1.2pt},
  goal/.style={b,fill=fgFill,very thick},
  lab/.style={font=\footnotesize\itshape,text=ink},
  node distance=6mm and 14mm]
  \node[atg] (mp) {modular prices};
  \node[atg,below=of mp] (pf) {product formula\\ for the prices};
  \node[atg,below=of pf] (cs) {concrete bookkeeping structure, satisfying the laws};
  \node[atg,below=of cs] (ce) {coarse estimate\\ for packets};
  \draw[fg proved] (mp) -- (pf);
  \draw[fg proved] (pf) -- (cs);
  \draw[fg proved] (mp.west) -- ++(-0.17,0) |- (ce.west);
  \begin{scope}[on background layer]
    \node[fg layer,fit=(mp)(ce),inner sep=10pt,label={[lab,label distance=1mm]below:built with ATG}] (grp) {};
  \end{scope}
  \node[thm,right=of pf] (bi) {budget inequality for every structure satisfying the laws};
  \node[b,above=of bi,text width=2.4cm,xshift=-1.0cm] (pn) {rate-free prime number theorem};
  \node[b,above=of bi,text width=1.6cm,xshift=1.8cm] (in) {local rules};
  \node[b,right=of ce] (sv) {collision savings at Frobenius-related primes};
  \draw[fg proved] (pn) -- (pn|-bi.north);
  \draw[fg proved] (in) -- (in|-bi.north);
  \draw[fg proved] (in.east) -- ++(0.35,0) |- (sv.east);
  \draw[fg proved,dashed] (cs.east) -| node[pos=0.25,below,lab] {applied to} (bi.south);
  \node[goal,right=of bi] (rh) {mechanism of \S5:\\ internal Riemann hypothesis};
  \draw[fg proved] (bi) -- (rh);
  \draw[fg proved] (sv.east) -| (rh.south);
  \draw[fg proved] (ce.east) -- ++(0.5,0) |- ++(0,-0.9) -| ([xshift=6mm]rh.south);
\end{tikzpicture}
\caption{What ATG supplies to the formal proof. Shaded boxes are built with ATG; the double box is a theorem about abstract bookkeeping structures, applied to the concrete one. Arrows indicate use, not sufficiency.}
\label{fig:role}
\end{figure}

The budget inequality used in \cref{sec:mechanism} is a theorem about every bookkeeping structure satisfying those laws, proved from them, from the prime number theorem without a rate and from certain local rules; it is then applied to the concrete structure. The local rules are statements, proved in the formal development, about the arithmetic at a single prime. For each prime and each embedding of the auxiliary field into a $p$-adic field they provide a $p$-adic model in which the divisibility conditions imposed on packets become ideals, and in which two conditions whose embeddings are related by a power of the Frobenius map overlap. The budget inequality for packets is of the same type as \eqref{s4:eq:budget}, but it is not deduced from that inequality. The local rules also supply the savings that arise when divisibility conditions collide at Frobenius-related primes, and the mechanism of \cref{sec:mechanism} turns the inequality, the savings and the coarse estimate into the internal Riemann hypothesis. Whether modularity is needed for this route is open (\cref{s10:q:modular}).

\FloatBarrier
\section{From arithmetic constraints to the critical line}\label{sec:mechanism}

The derivation below is our reading of the Lean source, checked by a second reader. The Lean kernel has checked the formal statements and their proofs; the mathematical meaning attached to them, and the names of the objects, are ours, and the Lean declarations are listed in \cref{app:lean}. For three ingredients, the inequality \eqref{s6:eq:interface}, the explicit formula and the test of Landau type, we have read the statements but not the full proofs. Throughout, $K$ is a Galois number field of degree $d$, and \cref{fig:flow} summarizes the argument.

The derivation rests on the following principle. Divisibility conditions are imposed on a family of algebraic integers, and satisfying them has a price in the size of the numbers. When two conditions are imposed through embeddings related by a power of the Frobenius map, one partly implies the other, and the price of satisfying both falls at that prime. The budget inequality bounds the total price by a single global size. Since the savings carry the weight $\log p$ and accumulate over prime powers, this bound becomes a constraint on sums over prime powers.

\subsection{Packets, scales and tags}
The arithmetic objects of the mechanism are finite families of distinct vectors of algebraic integers of $K$, one coordinate for each lane of a model described below, organized by a bookkeeping structure of the formal proof. We call such a family a \term{packet}. A packet $x$ has a \term{height} $h(x)$, which measures the archimedean size of its elements, and an \term{entropy} $e(x)$, which measures on a logarithmic scale how many elements it has; both are normalized by the number of lanes.

Divisibility conditions are imposed on packets along intervals of a positive scale parameter. The formal proof embeds a packet in a model built from Witt vectors, and the scale is a spectral coordinate of that model, which the source calls momentum; a condition at a given scale is a condition on the corresponding spectral component. Such an interval $b=[b_-,b_+]$ is called a \term{range}, and it carries the mass
\[
\mu_b=\int_{b_-}^{b_+}\frac{dr}{r^2}=\frac1{b_-}-\frac1{b_+}.
\]
Given an embedding $\iota$ of $K$ into a larger field, a packet is \term{tagged} on $b$ with order $m$ along $\iota$ if, at every finite place of the larger field and for every subrange of $b$, its elements satisfy a local condition of order $m$ attached to the scales of that subrange. What matters below is that a tag is a divisibility requirement of order $m$ imposed at all finite places at once, and that it is costly to satisfy. The embedding $\iota$ is the \term{colour} of the tag; the Galois group of $K$ permutes the colours.

\subsection{The budget inequality for packets}
For a packet $x$, a range $b$ and an order $m$, the formal proof defines the \term{excess}
\begin{equation}\label{s6:eq:excess}
\excess_b^m(x)=h(x)-\frac{m\,\mu_b}{d}\,e(x),
\end{equation}
the height minus the size that the tag is expected to require. The basic arithmetic constraint of the mechanism is a budget inequality in the sense of \cref{sec:atg}, although it is not derived from \eqref{s4:eq:budget}. In the analogy with \eqref{s4:eq:budget}, the cost of the tags plays the role of the summed local savings and the height plays the role of the global size. If a packet is tagged at all finite places on ranges $b_1,\dots,b_k$ with orders $m_1,\dots,m_k$, the ranges carrying the same colour being disjoint, then
\begin{equation}\label{s5:eq:harvest}
\Bigl(\sum_{i=1}^{k}\frac{m_i\,\mu_{b_i}}{d}\Bigr)\,e(x)\ \le\ h(x).
\end{equation}
For packets, whose elements are distinct vectors by definition, this says exactly that the excess taken at the total rate is non-negative; for the more general families of the bookkeeping structure, whose elements may repeat, the inequality in the source is weaker. The formal proof establishes \eqref{s5:eq:harvest} for every bookkeeping structure satisfying certain laws, using the prime number theorem without a rate and certain local rules; ATG enters through the construction of the concrete structure (\cref{sec:zeta}).

Taken alone, \eqref{s5:eq:harvest} is an upper bound for the entropy of a tagged packet. The formal proof applies it to packets whose excess can also be computed in a second way.

\subsection{Frobenius congruences and collision savings}
Let $x_1,\dots,x_k$ be packets tagged on ranges $A_1,\dots,A_k$ with orders $m_1,\dots,m_k$ and colours $\sigma_1,\dots,\sigma_k$. Merging them gives a packet $z$ that carries all the tags at once, so \eqref{s5:eq:harvest} applies to $z$. Its height and entropy, on the other hand, can be estimated from those of the parts. If the tags did not interact, the excess of $z$ would be at most the sum of the excesses of the parts. They do interact, because of the congruence $a^p\equiv a\pmod p$ and its generalizations.

Let $p$ be a prime, $j\ge1$, and let $\iota,\kappa$ be two colours that are related by the $j$-th power of Frobenius at a place above $p$, in the sense that
\[
\bigl\|\kappa(a)-\iota(a)^{p^j}\bigr\|<1\qquad\text{for every algebraic integer $a$ of $K$}
\]
in the corresponding $p$-adic absolute value; in the formal proof such colours are supplied for unramified $p$. In the model, the $j$-th power of Frobenius multiplies the spectral coordinate by $p^j$, much as raising $e^{2\pi i\xi x}$ to the power $p^j$ multiplies the frequency $\xi$ by $p^j$; the analogy is ours, the multiplication is a lemma of the development. A condition imposed through $\iota$ on a range $A$ is therefore transported to the range $p^jA$, and where $p^jA$ overlaps a higher range $B$ it already implies part of a condition imposed through $\kappa$ on $B$. The two requirements collide, and the local cost of the combined requirement falls short of the baseline cost for the combined order. The formal proof quantifies the saving: it is at least
\begin{equation}\label{s5:eq:saving}
m\,n\,\log p\cdot\mu\bigl(p^jA\cap B\bigr),
\end{equation}
where $m$ and $n$ are the orders of the two tags and $\mu$ is the mass defined above, under conditions on the widths and the relative position of the ranges.

\input{figures/style}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fg,x=4cm,y=1cm,
  bar/.style={line width=3.2pt,ink},
  img/.style={line width=1.2pt,ink,dashed},
  lab/.style={font=\footnotesize,text=ink}]
  \fill[pattern=north east lines,pattern color=black!55] ({ln(4)},0.95) rectangle ({ln(6)},2.05);
  \draw[fg proved] (-0.08,0) -- (3.0,0) node[right,lab] {scale $r$ (logarithmic)};
  \foreach \r in {1,2,3,4,6,8,18} \draw[ink] ({ln(\r)},0.07) -- ({ln(\r)},-0.07) node[below,lab] {$\r$};
  \draw[ink] ({ln(9)},0.07) -- ({ln(9)},-0.07) node[below right=-1pt and -2pt,lab] {$9$};
  \draw[bar] ({ln(1)},1) -- ({ln(2)},1) node[midway,above=2pt,lab] {$A$};
  \draw[img] ({ln(3)},1) -- ({ln(6)},1) node[pos=0.25,below=2pt,lab] {$3A$};
  \draw[img] ({ln(9)},1) -- ({ln(18)},1) node[midway,below=2pt,lab] {$9A$};
  \draw[bar] ({ln(4)},2) -- ({ln(8)},2) node[midway,above=2pt,lab] {$B$};
\end{tikzpicture}
\caption{Collision of two tags at $p=3$. Only the image $3A$ meets $B$, and the guaranteed saving is proportional to the mass of the hatched overlap.}
\label{fig:collision}
\end{figure}

A small example shows how primes appear. Take $A=[1,2]$ and $B=[4,8]$. For $p=3$ and $j=1$ the image $3A=[3,6]$ overlaps $B$ in $[4,6]$, of mass $\tfrac14-\tfrac16=\tfrac1{12}$, and the guaranteed saving is $\tfrac1{12}\,mn\log3$. For $j=2$ the image $9A=[9,18]$ misses $B$ and the bound \eqref{s5:eq:saving} gives nothing (\cref{fig:collision}). Summed over all prime powers, the guaranteed saving between $A$ and $B$ is a weighted sum over those $p^j$ that carry $A$ onto $B$, with weight $\log p$ times the overlap. The formal proof uses only this lower bound, not the exact saving. This is the point at which prime numbers enter an inequality that was stated in terms of scales.

The saving \eqref{s5:eq:saving} is a product of two orders. Merging the packets one by one and applying \eqref{s5:eq:harvest} to the result, the formal proof obtains
\begin{equation}\label{s6:eq:price}
\sum_{1\le i<j\le k}m_im_j\,\mathrm{sav}_{ij}(\sigma_i,\sigma_j)\ \le\ \sum_{i=1}^{k}\excess(x_i)+(\text{prepaid terms}),
\end{equation}
where $\mathrm{sav}_{ij}$ is the sum of the guaranteed savings \eqref{s5:eq:saving} between the $i$-th and $j$-th tags. The non-negativity of one excess, that of the merged packet, has become an upper bound for a quadratic form in the orders whose coefficients are prime-power sums.

\subsection{Averaging over the Galois group}
Whether two colours match at a prime depends on the Frobenius class of that prime in $\Gal(K/\Q)$. The formal proof removes this dependence by recolouring each packet at random. For $a\in[-1/d,1]$ it uses on the Galois group the distribution
\[
\nu_a=a\,\delta_{1}+(1-a)\,\mathrm{unif},
\]
where $\delta_1$ is the point mass at the identity and $\mathrm{unif}$ the uniform distribution. It gives the identity the weight $a+(1-a)/d\ge0$ and every other element the weight $(1-a)/d$. If the $i$-th packet is recoloured according to $\nu_{a_i}$, the expected saving of a pair becomes
\begin{equation}\label{s6:eq:blend}
c\,\Sigma_K(A,B)+(1-c)\,\Sigma_\Q(A,B),\qquad c=a_ia_j ,
\end{equation}
up to a normalizing factor $d$, where $\Sigma_K$ and $\Sigma_\Q$ are sums over powers of unramified primes weighted by the von Mangoldt functions of $K$ and of $\Q$ and by the overlaps of the ranges. In our reading the averaging plays the role that Chebotarev's density theorem plays classically. The coefficient $c$ is negative when one of the two parameters is negative and the other positive; this will matter in the last step.

\subsection{From prime powers to zeros}
Bounding the individual excesses on the right of \eqref{s6:eq:price} by the coarse estimate mentioned in \cref{sec:map}, and replacing the orders by real amplitudes $f_i$, the formal proof arrives at an inequality of the form
\begin{equation}\label{s6:eq:interface}
0\ \le\ d\cdot\excess(z)+\mathrm{fees}+\sum_{i<j}f_if_j\,e^{(i+j)/2}\Bigl[\mathrm{pole}(A_i,A_j)-\Sigma_{a_ia_j}(A_i,A_j)\Bigr].
\end{equation}
Here the sum runs over the pairs of ranges of the merged configuration, and each range is labelled by the logarithm of its position on the scale axis, so that the indices $i$ and $j$ are real numbers and $j-i$ is the logarithmic distance between two ranges; $\Sigma_c$ denotes the combination \eqref{s6:eq:blend}, $\mathrm{pole}$ is an explicit main term, and the fees are controlled error terms.

Inequality \eqref{s6:eq:interface} is a lower bound for a quadratic form in the amplitudes whose coefficients are prime-power sums. Everything that leads to it is arithmetic. It uses the zeta functions of $\Q$ and $K$ only through the coefficients of their Euler products, together with the prime number theorem without a rate in the proof of \eqref{s5:eq:harvest}. The latter rests on the non-vanishing of $\zeta$ on the line $\Re s=1$. No information on zeros inside the critical strip has been used.

The explicit formula, proved in the development, rewrites $\Sigma_K$ and $\Sigma_\Q$ as a main term minus a sum over the zeros of $\xi_K$ and $\xi_\Q$. The main term cancels $\mathrm{pole}$, and the oscillating part becomes the kernel
\begin{equation}\label{s6:eq:kernel}
\kappa_K(t)=\sum_{\rho}w(\rho)\,e^{t(\rho-1/2)},\qquad t=j-i ,
\end{equation}
summed over the zeros $\rho$ of $\xi_K$, counted with multiplicity, with weights $w(\rho)$ that depend on the shapes of the ranges. A zero on the critical line contributes a bounded oscillation, whereas a zero with $\Re\rho>\tfrac12$ contributes a term of size $e^{t(\Re\rho-1/2)}$. The diagonal terms that remain are bounded again with the coarse estimate.

For pairs of ranges with a single shift this replacement is unconditional. For general configurations the formal proof permits it only if the Riemann hypothesis for $\Q$ and $K$ is already known, and the derivation of the Riemann hypothesis uses the first alternative only; the second is used afterwards for the sharp estimate. Specialized to two ranges at distance $t$, with parameter $1$ on the first and $c$ on the second, the result is a constant $B$ with
\begin{equation}\label{s6:eq:onesided}
c\,\kappa_K(t)+(1-c)\,\kappa_\Q(t)\ \ge\ -Bt\qquad\text{for all large $t$ and all } c\in[-1/d,1].
\end{equation}
The right side grows linearly in $t$, while a zero off the line would contribute exponentially.

\subsection{The critical line}
A one-sided bound does not immediately exclude zeros off the line, for two reasons. The terms of \eqref{s6:eq:kernel} oscillate, so large contributions of different zeros might cancel; and a real zero $\rho>\tfrac12$ contributes a term $e^{t(\rho-1/2)}$ of constant sign, which a lower bound cannot see. The classical tool for the first difficulty is Landau's theorem on Dirichlet series with non-negative coefficients \cite{Landau-1909}: a sum of exponentials bounded on one side cannot have its dominant growth carried by oscillating terms alone. The formal proof contains a test of this type. As we read it, the internal Riemann hypothesis for a field follows from a bound
\[
|\kappa(t)|\ \le\ \sigma\,\kappa(t)+Ct\qquad\text{for all large }t,
\]
provided that $\sigma=0$, or that the internal zeta function has no real zeros. For $\sigma=1$ this is a one-sided bound and for $\sigma=0$ a two-sided one.

For $\Q$ the one-sided version is used. Taking $c=0$ in \eqref{s6:eq:onesided} leaves $\kappa_\Q(t)\ge-Bt$. The development proves separately that $\xi_\Q$ has no real zeros, using the absence of zeros outside the strip and a direct estimate of the defining integrals at $s=2$ and $s=4$, without any information on zeros inside the strip. The test then gives the internal Riemann hypothesis for $\Q$. Up to this step the derivation assumes no information on zeros inside the critical strip. The absence of real zeros of $\xi_\Q$ is such information, but it is not assumed: it is proved separately, as just described, and it is used here and nowhere else in the mechanism.

For $K$ the two-sided version is used. The lower bound is the case $c=1$ of \eqref{s6:eq:onesided}. The upper bound comes from the negative value $c=-1/d$ allowed by the averaging: with a negative coefficient in front of $\kappa_K$, the inequality becomes $\kappa_K(t)\le(d+1)\,\kappa_\Q(t)+dBt$, and $\kappa_\Q(t)$ is now bounded because the Riemann hypothesis for $\Q$ is known. Together these give $|\kappa_K(t)|=O(t)$, and the test with $\sigma=0$ gives the internal Riemann hypothesis for $K$, with no need to know anything about real zeros of $\xi_K$.

\subsection{The shape of the argument}
In this derivation the budget inequality is not opposed to any lower bound. For a merged packet it is the non-negativity of an excess, and that one-sided inequality, transported by the explicit formula, is handed directly to the test of Landau type. Several further inputs are needed. The coarse estimate for packets is used twice, on the side of the primes and for the diagonal terms on the side of the zeros. The merging laws and the local rules supply the collision savings. The averaging over the Galois group provides the negative parameters that give the upper bound for $K$. Finally, the development proves the analytic lemmas that are used, namely the explicit formula, the absence of zeros outside the strip, the absence of real zeros of $\xi_\Q$ and the test itself.

The shape is reminiscent of Weil's criterion, which characterizes the Riemann hypothesis by the positivity of a quadratic form built from the explicit formula \cite{Weil-1952}. Here too a quadratic form with coefficients given by the explicit formula is bounded below, and a zero off the line would violate the bound. The form and the test functions are not Weil's, the bound is only up to a term linear in $t$, and the lower bound is supplied by arithmetic rather than by analysis.

\input{figures/style}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fg,
  eq/.style={font=\small,text=ink,inner sep=2pt},
  tool/.style={font=\footnotesize\itshape,text=ink,anchor=west},
  y=1.05cm]
  \node[eq] (e1) at (0,0) {$\excess(z)\ \ge\ 0$ \quad for the merged packet $z$};
  \node[eq] (e2) at (0,-1.3) {$\displaystyle\sum_{i<j}m_im_j\,\mathrm{sav}_{ij}\ \le\ \sum_i\excess(x_i)+\cdots$};
  \node[eq] (e3) at (0,-2.6) {$\mathrm{sav}_{ij}\ \rightsquigarrow\ c\,\Sigma_K+(1-c)\,\Sigma_\Q,\qquad c=a_ia_j$};
  \node[eq] (e4) at (0,-3.9) {$\displaystyle 0\ \le\ \cdots+\sum_{i<j}f_if_j\,e^{(i+j)/2}\bigl[\mathrm{pole}-\Sigma_{c}\bigr]$};
  \node[eq] (e5) at (0,-5.7) {$c\,\kappa_K(t)+(1-c)\,\kappa_\Q(t)\ \ge\ -Bt$};
  \node[eq] (e6) at (-3.7,-7.4) {$c=0$:\ \ $\Re\rho=\tfrac12$ for $\xi_\Q$};
  \node[eq] (e7) at (3.7,-7.4) {$c=1,\,-\tfrac1d$:\ \ $\Re\rho=\tfrac12$ for $\xi_K$};
  \draw[fg proved] (e1) -- node[tool,xshift=4mm] {collisions at $p^j$} (e2);
  \draw[fg proved] (e2) -- node[tool,xshift=4mm] {Galois averaging} (e3);
  \draw[fg proved] (e3) -- node[tool,xshift=4mm] {coarse estimate} (e4);
  \draw[fg proved] (e4) -- node[tool,xshift=4mm,pos=0.72] {explicit formula} (e5);
  \draw[fg proved] (e5.south) -- (e6.north);
  \draw[fg proved] (e5.south) -- (e7.north);
  \node[tool,anchor=north] at (0,-6.25) {Landau test};
  \draw[fg proved] (e6.east) -- node[above,font=\footnotesize\itshape,text=ink] {RH for $\Q$} (e7.west);
  \draw[fgG,dashed,thick] (-6.2,-4.7) -- (6.2,-4.7);
  \node[font=\footnotesize\itshape,text=ink,anchor=south east] at (6.2,-4.68) {arithmetic};
  \node[font=\footnotesize\itshape,text=ink,anchor=north east] at (6.2,-4.72) {analysis of zeros};
\end{tikzpicture}
\caption{The derivation of the internal Riemann hypothesis. Each arrow leads from a statement to one derived from it, and its label names the main additional input. Above the dashed line no information on zeros inside the critical strip is assumed or used.}
\label{fig:flow}
\end{figure}

\FloatBarrier
\section{The zeta functions and the geometry behind the argument}\label{sec:zeta}

\subsection{The internal and the classical zeta functions}\label{sec:identification}
The internal Riemann hypothesis concerns the function $\xi_K$ of \eqref{s3:eq:xi}, which is defined inside the formal development and never compared there with the zeta functions of Mathlib. To know that the formal proof contains the classical Riemann hypothesis, one needs an identification of $\xi_K$ with the suitably completed and normalized classical zeta function.

Let $K$ have $r_1$ real and $r_2$ complex places and discriminant $d_K$. With the Gamma factors normalized as $\GR(s)=\pi^{-s/2}\Gamma(s/2)$ and $\GC(s)=(2\pi)^{-s}\Gamma(s)$, put $\Lambda_K(s)=|d_K|^{s/2}\GR(s)^{r_1}\GC(s)^{r_2}\zeta_K(s)$.

\begin{proposition}[The internal zeta function of $\Q$]\label{thm:A}
For all $s\in\C$, the right side being extended by continuity at $s=0,1$,
\[
\xi_\Q(s)=\tfrac12\,s(s-1)\,\pi^{-s/2}\,\Gamma(s/2)\,\zeta(s).
\]
Hence the internal Riemann hypothesis for $\Q$ is the Riemann hypothesis.
\end{proposition}

\begin{proposition}[The internal zeta functions of Galois fields]\label{thm:B}
For every Galois number field $K$, as meromorphic functions on $\C$,
\[
\xi_K(s)=2^{-(r_1+r_2)}\,s(s-1)\,\Lambda_K(s).
\]
Hence the internal Riemann hypothesis for $K$ is the Riemann hypothesis for $\zeta_K$.
\end{proposition}

The proof is the classical computation of Riemann and Hecke, applied to the definitions of the formal development; it has not been formalized.

For $\Q$ the internal function is exactly Riemann's $\xi$. The proof, given in \cref{app:zeta}, computes the Mellin moments of the measure behind $\xi_K$ for real $s>1$, extends the identity by analytic continuation, and compares zeros using theorems of the development on the location of the zeros of $\xi_K$. The classical facts it needs, namely the convergence of the Dirichlet series of $\zeta_K$ for $\Re s>1$, the identity theorem and the basic properties of $\Gamma$, were checked against Mathlib. The restriction to Galois fields comes from the way the development proves its results about $\xi_K$, not from the computation. With the more common normalization $\GC(s)=2(2\pi)^{-s}\Gamma(s)$ the constant becomes $2^{-r_1}4^{-r_2}$.

The formal proof thus contains a machine-checked proof of the internal Riemann hypothesis, and only our argument connects it with $\zeta$ and $\zeta_K$; \cref{app:zeta} lists what a formal link would require.

\subsection{Modular prices and the product formula}
The budget inequality \eqref{s5:eq:harvest} is stated for any bookkeeping structure that satisfies certain laws, and one can ask which part of ATG it needs. The question bears on the theory: its geometric functionals are characterized by several laws, and some functionals satisfy an additional arithmetic monotonicity called \term{modularity}. A functional is modular if it is monotone for a preorder in which one tensor lies below another when large tensor powers of the first can be obtained from a sum of subexponentially many copies of those of the second by local linear maps with controlled coefficients, up to an error divisible by a large power of $2$ and an error small in absolute value \cite{OAI-ATG,Eto-ITK}. The word has nothing to do with the modularity of elliptic curves.

In the formal proof, geometric functionals appear as prices, and the proof uses modular prices that satisfy a product formula. Modularity enters at this stage. The modular prices are used to construct the concrete bookkeeping structure, which supplies the laws, and they are used again in the construction of the coarse estimate for packets. The theorem that proves the budget inequality for every structure satisfying the laws does not mention them: none of the modules on which it depends through imports defines or uses modular prices or the product formula. This is a statement at the level of names and imports, which is coarser than a list of the constants actually used, and uses through type-class instances would not be visible to it.

These observations locate the use of modularity in the formal proof: it serves to build a system of prices with a product formula and the objects to which the budget inequality is applied, while the proof of the inequality itself does not refer to it by name or import. They do not show that modularity can be removed. Whether the prices can be constructed without it is open (\cref{s10:q:modular}).

The comparison relation by which the formal proof defines modularity agrees with the two-error preorder $\pM$ of ATG as formulated in \cite[Def.~4.1]{Eto-ITK}, on rational tensors with a finite non-empty set of sites and finite alphabets; the two definitions differ only in how two parameters are quantified (\cref{s9:prop:comparison}, proved in \cref{app:zeta}). By \cite[Thm.~4.3]{Eto-ITK} it follows that the modular prices of the formal proof are monotone for Alp\"oge's preorder $\pA$ on the rational tensors of this domain.

\FloatBarrier
\section{Mathematical implications and verification}\label{sec:lessons}

\subsection{Three proofs, two roles}
In OpenAI's proof of the extended Riemann hypothesis \cite{OAI-ERH}, a zero off the critical line would produce, through the explicit formula, a persistent excess of primes. Congruences $z^p\equiv z\pmod p$ turn that excess into local savings for a suitable tensor, the budget inequality bounds the savings from above, and a lower bound from the geometric laws of ATG, through the mean width of a configuration, contradicts it. OpenAI's proof of the $abc$ conjecture \cite{OAI-ABC} has the same logical form, with savings coming from decompositions chosen separately at each place and a lower bound from a residue functional in positive characteristic. In both, the budget inequality is one side of a contradiction, and what it proves is that something does not exist.

In the formal proof of the rank equality the same kind of inequality has a second role. No lower bound is set against it. Applied to merged packets it is a positivity statement, and the explicit formula carries this positivity from primes to zeros. The direction of the analytic bridge is reversed as well: in \ERH{} analysis goes from a hypothetical zero to primes, here it goes from primes to zeros. Alp\"oge's proof of the extended Riemann hypothesis \cite{ALP-LEAN}, which does not use ATG by name, is closer to this pattern, since it derives a one-sided bound for a smoothed count of prime ideals and concludes with an argument of Landau type \cite[\S5]{Eto-ITK}.

\subsection{Two questions}
The formal proof raises two questions about the foundations of ATG.

\begin{question}\label{s10:q:axioms}
Which axioms of ATG imply the budget inequality for packets, the collision savings and the subadditivity of merging? Do the savings and the merging rules follow from the existing axioms, or do they have axiomatic content of their own?
\end{question}

In the formal proof the savings are supplied by local rules and the subadditivity by the laws of the constructed bookkeeping structure. A positive answer would show that the mechanism of \cref{sec:mechanism} is a consequence of the theory as it stands. A negative one would identify new axioms. The manuscript \ITK{} asks the corresponding question for the estimates used in the proofs of the extended Riemann hypothesis.

\begin{question}\label{s10:q:modular}
Can a system of prices with a product formula, of the kind used in the formal proof, be constructed without modularity, for instance from functionals that are only monotone for asymptotic restriction?
\end{question}

Modularity is used in the formal proof to obtain the product formula, which is a property of particular prices and not of all functionals. A positive answer would remove modularity from this route to the Riemann hypothesis. A monotonicity result of Gehring for regularized support functionals \cite{Gehring-RTR} may bear on this question; we have not verified it, and monotonicity alone would not provide the prices, their normalization or the product formula.

\subsection{Verification}
We built the formal proof from source with the Lean and Mathlib versions fixed by its repository, and the Lean kernel accepted it. Its main theorem, the rank equality for all elliptic curves over $\Q$, depends only on the three standard axioms of Lean, as do the internal Riemann hypothesis and the effective prime number theorem. The constants on which the main theorem depends include the internal Riemann hypothesis and its proof, but none of the main theorems of OpenAI's formal development of the extended Riemann hypothesis. Sutherland has independently checked the same version with a comparator tool and four independent kernels \cite{Sutherland-BSD}; those checks are his, and we did not run such tools ourselves. That the formal statement means the rank equality \eqref{s1:eq:bsd} is our judgment and depends on Mathlib's definitions.

The search for inputs of Riemann-hypothesis strength under another name is static. It read the types of all hypotheses on the route to the internal Riemann hypothesis, scanned the imported modules for vocabulary about primes and zeros, and traced the one place where a proposition of that strength is passed on, which turned out to be a re-use of the effective prime number theorem already proved. Several proof bodies remain unread, including those of the explicit formula, of the test of Landau type and of the construction of modular prices. \Cref{app:verification} records the details.

\FloatBarrier
\section{Conclusion}\label{sec:conclusion}

As we read \RHE{} and \BSDp, the Riemann hypothesis enters the proof of the rank conjecture through prime sums over auxiliary number fields, which must be known with square-root accuracy before the contribution of the rank can be isolated. The preprints \RHE{} and \Sha{} supply that accuracy by citing OpenAI's earlier proof of the extended Riemann hypothesis. The formal proof produces it internally, for the fields it needs, from an inequality of the budget type that is basic to the theory which also builds its elliptic objects. A formal proof of the rank equality thus contains, as a lemma, a proof of an internal Riemann hypothesis for $\Q$, which a classical computation identifies with the classical one, and whose arithmetic part is a statement about divisibility and size.

Inequalities of this budget type therefore have two uses in arithmetic tensor geometry, as an upper bound set against a hypothetical counterexample and as a positivity that classical analysis turns into information about zeros. Whether the collision savings and the merging rules required by the second use follow from the axioms of the theory, and whether modularity can be avoided in building the prices, are the questions that this proof leaves open.

The conclusions rest on a machine-checked formal proof, on our reading of its source, and on an identification of the zeta functions that has not been formalized. The OpenAI preprints themselves are unrefereed. Formalizing the identification and reading the remaining proof bodies would close the gaps that we have marked.

\FloatBarrier
\section*{Use of AI tools}\label{sec:ai}
This work was carried out with AI tools under the author's direction.
The build and analysis of the formal proof, the reading of the Lean source and of the OpenAI preprints, the proofs and the drafting of this paper were done with Anthropic's Claude models (Claude Opus~5.5 and Claude Fable~5.2, in Claude Code).
Another family (OpenAI Codex) was used for verification of the outcome. Any remaining errors are the author's responsibility.

\section*{Data and code availability}
The formal proof studied here is publicly available \cite{OAI-LEAN}. The build logs, dependency closures and scripts used in this study, including those for the numerical examples of \cref{sec:bsd}, are retained privately. Readers interested in them are welcome to contact the author.

\appendix
\FloatBarrier
\section{The internal zeta functions and the comparison relation}\label{app:zeta}

\subsection{Proof of \texorpdfstring{\cref{thm:A,thm:B}}{Theorems 6.1 and 6.2}}
Let $s>1$ be real. The function $\xi_K$ of \eqref{s3:eq:xi} is built from a measure on the real line obtained from pairs formed by a fractional ideal and an archimedean point. Writing the measure as a sum over the integral ideals $\mathfrak a$ of $K$, with $\mathfrak a^{-1}$ in the first coordinate, and integrating over the archimedean coordinates with Tonelli's theorem, one finds that its Mellin moment is
\[
|d_K|^{s/2}\,\Bigl(\sum_{\mathfrak a}N\mathfrak a^{-s}\Bigr)\,\prod_{w\mid\infty}I_w(s),
\]
with one integral for each archimedean place $w$. The substitution $u=e^{2y}$ evaluates them:
\[
I_w(s)=\int_\R e^{sy-\pi e^{2y}}\,dy=\tfrac12\,\GR(s)\quad\text{($w$ real)},\qquad
I_w(s)=\int_\R e^{2sy-2\pi e^{2y}}\,dy=\tfrac12\,\GC(s)\quad\text{($w$ complex)}.
\]
The moment is therefore $2^{-(r_1+r_2)}\Lambda_K(s)$. A reflection identity proved in the formal development expresses $\xi_K(s)$, for real $s>1$, as $s(s-1)$ times this moment, so the identity of \cref{thm:B} holds on $(1,\infty)$. This computation does not use the Galois hypothesis; a second derivation through a factorization of $\xi_K$ proved in the development gives the same result.

Both sides are holomorphic on $\Re s>1$: the left side because the development proves that $\xi_K$ is entire, the right side because the Dirichlet series of $\zeta_K$ converges absolutely and locally uniformly there and $\Gamma$ has neither zeros nor poles for $\Re s>0$. By the identity theorem they agree on $\Re s>1$. Since $1/\Gamma$ is entire, the quotient
\[
\frac{2^{r_1+r_2}\,\xi_K(s)}{s(s-1)\,|d_K|^{s/2}\,\GR(s)^{r_1}\,\GC(s)^{r_2}}
\]
is meromorphic on $\C$ and coincides with the Dirichlet series of $\zeta_K$ on $\Re s>1$, so it is the continuation of $\zeta_K$. This proves the identities; Hecke's continuation theorem is not needed.

In the strip $0<\Re s<1$ none of the factors $s(s-1)$, $|d_K|^{s/2}$, $\GR$, $\GC$ vanishes or has a pole, so $\xi_K$ and $\zeta_K$ have the same zeros there, with multiplicities. Outside the strip $\xi_K$ has no zeros, by a theorem of the development proved for Galois $K$, and $\xi_K(0)=\xi_K(1)=\mathrm{pole}_K\neq0$. The zeros of $\xi_K$ are therefore exactly the zeros of $\zeta_K$ in the strip. For $\Q$ the constant $\mathrm{pole}_\Q$ equals $\tfrac12$, which gives \cref{thm:A}. \qed

The classical facts used are the absolute convergence and holomorphy of the Dirichlet series of $\zeta_K$ on $\Re s>1$, the identity theorem with uniqueness of continuation, and the absence of zeros of $\Gamma$ with the entireness of $1/\Gamma$. We checked them against Mathlib, where the convergence follows in a few lines from the asymptotic count of ideals of bounded norm and general lemmas on $L$-series. The proof does not use the Euler product for general $K$, the orders of the trivial zeros, or the non-vanishing of $\zeta_K$ on $\Re s=1$. Extending \cref{thm:B} to non-Galois fields would require that non-vanishing, because the development proves the absence of zeros outside the strip only for Galois fields.

With the standard normalization $\GC(s)=2(2\pi)^{-s}\Gamma(s)$ used by Neukirch \cite{Neukirch-1999} and Mathlib, the constant in \cref{thm:B} becomes $2^{-r_1}4^{-r_2}$. Comparing residues at $s=1$ with the class number formula gives $\mathrm{pole}_K=hR/(2^{r_2}w)$ in the usual notation; this is a consistency check only.

\subsection{A formal link}
A formal version of \cref{thm:A,thm:B} would have to prove in Lean, for real $s>1$, the moment identity above with Mathlib's \lean{riemannZeta} and \lean{NumberField.dedekindZeta}; the identity $\xi_\Q(s)=\tfrac12s(s-1)\Lambda_0(s)+\tfrac12$ for all $s$, where $\Lambda_0$ is Mathlib's entire completed zeta function; the meromorphic continuation of $\zeta_K$ for general $K$, which Mathlib lacks but which could be defined through $\xi_K$; and the equivalence of the internal Riemann hypothesis with Mathlib's \lean{RiemannHypothesis} and with its analogue for $\zeta_K$. Mathlib at the commit used provides the integral representation of $\Gamma$, the completed Riemann zeta function, the Dirichlet series of $\zeta$ for $\Re s>1$, and the ingredients for the convergence of \lean{dedekindZeta}. None of the required statements has been formalized by us.

\subsection{The comparison relation}
The formal proof defines modularity of a price through a comparison relation between tensors. It compares tensor powers up to an error divisible by a power of $2$ and an error small in absolute value, with at most $2^{\lfloor n/c\rfloor}$ copies at precision $c$. The preorder $\pM$ of \cite[Def.~4.1]{Eto-ITK} has the same components but quantifies a growth bound $\varepsilon$ for the number of copies, at most $2^{\varepsilon n}$, independently of the precision $c$.

\begin{proposition}[Two forms of the two-error preorder]\label{s9:prop:comparison}
Let the set of sites be finite and non-empty and the alphabets finite. For rational tensors $t$ and $u$, the comparison relation of the formal proof holds between $t$ and $u$ if and only if $t\pM u$.
\end{proposition}

The statement is an elementary comparison of the two definitions.

\begin{proof}
Suppose $t\pM u$ and let $c\ge1$ be the precision required by the formal relation. Apply the definition of $\pM$ with this $c$ and $\varepsilon=1/(2c)$. For $n\ge2c$ one has $\lfloor n/c\rfloor\ge n/(2c)=\varepsilon n$, so the copies allowed by $\pM$ are among those allowed by the formal relation; the local maps and the two errors correspond, up to constants in the height bounds. Conversely, given $\varepsilon>0$ and $c\ge1$, apply the formal relation at precision $c'=\max(c,\lceil1/\varepsilon\rceil)$. The number of copies is at most $2^{\lfloor n/c'\rfloor}\le2^{\varepsilon n}$, and since both errors shrink as the precision grows, the errors allowed at precision $c'$ are allowed at precision $c$.
\end{proof}

By \cite[Thm.~4.3]{Eto-ITK}, $\pM$ coincides with Alp\"oge's preorder $\pA$ on integral tensors, and $\pA$ implies $\pM$ on all rational tensors. A modular price of the formal proof is therefore monotone for $\pA$ on the rational tensors of the domain above. Whether it is a modular flat in the sense of \cite[Def.~4.4]{Eto-ITK} would require a correspondence between the prices of the formal proof and the placed functionals of \ITK, which has not been established.

\section{Lean declarations and dependencies}\label{app:lean}

The text uses descriptive names for the objects and theorems of the formal proof. \Cref{tab:dictionary} gives the Lean declaration behind each of them. Names are given relative to the namespace \lean{OAI.NumberTheory.RankCircuits}, except those beginning with \lean{BSD}, \lean{EllipticRank} or \lean{WeierstrassCurve}, which are relative to \lean{OAI.NumberTheory} or absolute. All of them occur in the dependency closure of the formal rank equality in the repository \cite{OAI-LEAN}, at the commit recorded in \cref{app:verification}.

\input{figures/style}
\begin{figure}[tp]
\centering
\begin{tikzpicture}[fg,
  m/.style={fg lean,text width=4.3cm,minimum height=8mm},
  s/.style={fg lean,text width=3.6cm,minimum height=8mm},
  node distance=8mm]
  \node[m] (bsd) {\lean{weakBSD}\\ rank equality \eqref{s1:eq:bsd}};
  \node[m,below=of bsd] (pnt) {\lean{RADCOM.pnt\_effective}\\ $\theta(e^x)=e^x+O(e^{x/2}(1+x)^2)$};
  \node[m,below=of pnt] (line) {\lean{DES.Shadow.line}\\ $\lean{RH}\,\Q\wedge\lean{RH}\,K$};
  \node[m,below=of line] (shadow) {\lean{Shadow}: lower bound for a\\ quadratic form in the zeros};
  \node[m,below=of shadow] (profile) {\lean{Offered.profile}, \lean{master}:\\ one-sided inequality for prime-power sums};
  \node[m,below=of profile] (harvest) {\lean{Harvest}: prepaid excess $\ge0$};
  \node[s,left=12mm of profile] (coarse) {\lean{Coarse}: one-band packets\\ from gates, a linear program\\ and modular prices};
  \node[s,right=12mm of profile] (rebate) {\lean{Rebates}: collision savings\\ from Frobenius congruences};
  \node[s,right=12mm of shadow] (explicit) {explicit formula,\\ theta-integral $\xi$};
  \node[s,right=12mm of line] (landau) {pole test of Landau type};
  \node[s,left=12mm of harvest] (laws) {\lean{Laws}: desk laws\\ (from the host, \lean{Apex.hospitality})};
  \node[s,right=12mm of harvest,text width=4.2cm] (pntb) {\lean{PNT.Basic}: rate-free PNT, via\\ explicit formula and non-\\vanishing on $\Re s=1$};
  \node[fg cited,text width=3.6cm,below=6mm of laws] (mod) {modular prices and\\ product formula (\lean{PF})};
  \draw[fg proved] (pnt) -- (bsd);
  \draw[fg proved] (line) -- node[right,font=\footnotesize]{\lean{Zeta.effective}} (pnt);
  \draw[fg proved] (shadow) -- (line);
  \draw[fg proved] (profile) -- (shadow);
  \draw[fg proved] (harvest) -- (profile);
  \draw[fg proved] (coarse) -- (profile);
  \draw[fg proved] (coarse) |- (shadow);
  \draw[fg proved] (rebate) -- (profile);
  \draw[fg proved] (explicit) -- (shadow);
  \draw[fg proved] (landau) -- (line);
  \draw[fg proved] (laws) -- (harvest);
  \draw[fg proved] (pntb) -- (harvest);
  \draw[fg proved] (mod) -- (laws);
  \node[s,left=12mm of line] (calib) {\lean{Calibrated}: sharp\\ multi-band calibration};
  \draw[fg open] (line) -- (calib);
\end{tikzpicture}
\caption{Dependencies in the Lean development. Arrows point from a statement to its user; the shaded box marks where modularity enters, and the dashed arrow marks the re-use of the internal Riemann hypothesis for $K$ in the sharp estimate.}
\label{fig:route}
\end{figure}

{\small
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{6.9cm}>{\raggedright\arraybackslash}p{2.9cm}@{}}
\caption{Dictionary between the names used in the text and the Lean declarations.}\label{tab:dictionary}\\
\toprule
Name in the text & Lean declaration & Kind\\
\midrule
\endfirsthead
\toprule
Name in the text & Lean declaration & Kind\\
\midrule
\endhead
\bottomrule
\endfoot
formal rank equality & \lean{WeierstrassCurve.Affine.Rat.weakBSD} & theorem\\
internal zeta function $\xi_K$ \eqref{s3:eq:xi} & \lean{Zeta.xi} & definition\\
internal Riemann hypothesis & \lean{Zeta.RH} & proposition\\
effective prime number theorem \eqref{s3:eq:pnt} & \lean{PNT.Effective}; proved as \lean{BSD.RADCOM.pnt\_effective} & proposition; theorem\\
prime number theorem without a rate & \lean{PNT.Basic}; proved as \lean{Zeta.basic} & proposition; theorem\\
derivation of the internal Riemann hypothesis & \lean{DES.Shadow.line} & theorem\\
from the Riemann hypothesis for $\Q$ to the effective prime number theorem \eqref{s3:eq:pnt} & \lean{Zeta.effective} & theorem\\
bookkeeping laws & \lean{DeskTheory.Laws} & class\\
packet & \lean{Sharp.Batch} & structure\\
range of scales & \lean{Band} & structure\\
tag & \lean{Sharp.Batch.Tagged}, \lean{Sharp.PowerTag} & predicates\\
excess \eqref{s6:eq:excess} & \lean{Sharp.Batch.excess} & definition\\
budget inequality for packets \eqref{s5:eq:harvest} & \lean{DeskTheory.Harvest}; proved by \lean{DeskTheory.Proof.harvest} & class; theorem\\
collision savings \eqref{s5:eq:saving} & \lean{Analytic.Rebates}, \lean{Analytic.RebatesAt.multi} & class; field\\
merging of packets & \lean{DES.merge}, \lean{DES.Offered.build} & lemmas\\
bound for pairwise savings \eqref{s6:eq:price} & \lean{DES.Offered.price} & lemma\\
Galois averaging \eqref{s6:eq:blend} & \lean{DES.law}, \lean{DES.saving\_avg} & definition; lemma\\
prime-side inequality \eqref{s6:eq:interface} & \lean{DES.Offered.profile}, \lean{DES.master} & lemma; theorem\\
coarse estimate for packets & \lean{Analytic.Coarse}; constructed in \lean{Sharp.Protocols.Studio.coarse} & proposition; theorem\\
sharp estimate for packets & \lean{Analytic.Calibrated} & proposition\\
replacement of prime sums by zeros & \lean{DES.swap\_to\_ping} & lemma\\
condition for replacing prime sums by zeros (single shift or Riemann hypothesis known) & \lean{DES.ReadyRH} & definition\\
absence of real zeros of $\xi_\Q$ & \lean{Zeta.no\_real\_zero} (module \lean{Analytic.Zeta.Edge}), applied in \lean{DES.rat\_frequency\_ne} & lemmas\\
lower bound \eqref{s6:eq:onesided} & \lean{DES.Shadow} & structure\\
test of Landau type & \lean{DES.line\_test}, \lean{DES.PoleTest.Basis.impossible} & lemmas\\
comparison relation & \lean{Modular.Comparison} & definition\\
modular price & \lean{Modular.Respects}, \lean{Scene.ModularPrices} & predicate; proposition\\
product formula for prices & \lean{PF.exists\_formula} & theorem\\
construction of the concrete bookkeeping structure & \lean{EllipticRank.Apex.hospitality} & theorem\\
entireness of $\xi_K$; zeros only in the strip & \lean{Zeta.xi\_entire}; \lean{Zeta.zeros\_strip} & theorems\\
\end{longtable}
}

The shortest chain of references from the formal rank equality to the internal Riemann hypothesis, computed from the dependency closure and read in the source, is
\begin{align*}
&\lean{production}\to\lean{Casting.fees}\to\lean{analyticStep}\to\lean{DES.destruction}\\
&\qquad\to\lean{fade}\to\lean{Shadow}\to\lean{Shadow.line}\to\lean{Zeta.effective},
\end{align*}
and \cref{fig:route} shows the surrounding part of the dependency structure.

\section{Verification and scope}\label{app:verification}

\subsection{Five statements}
\Cref{tab:claims} separates five statements about the formal proof that are easily confused. Machine-checked means accepted by the Lean kernel in our build, and machine output means the literal output of a tool; proofs given in the paper have not been formalized, and AI-assisted checks are not peer review.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\textwidth}{@{}c>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
 & Statement & Status in this paper\\
\midrule
1 & The formal proof does not use the main theorems of OpenAI's formal development of the extended Riemann hypothesis. & Read off from machine output (\cref{app:verification}).\\
2 & The formal proof proves an internally defined Riemann hypothesis. & Machine-checked (\cref{sec:map,sec:mechanism}).\\
3 & The internal Riemann hypothesis is the classical one, for $\Q$ and for the fields that occur. & Proved in \cref{app:zeta}, not formalized; the classical facts on which the proof relies were checked against Mathlib; no formal link in Lean (\cref{sec:zeta}, \cref{app:zeta}).\\
4 & The formal proof does not assume analytic input of Riemann-hypothesis strength in another guise. & Holds within the static checks made and the proof bodies read (\cref{app:verification}).\\
5 & The Riemann hypothesis is mathematically indispensable for the rank equality. & No conclusion.\\
\bottomrule
\end{tabularx}
\vspace{0.3em}
\caption{Five statements about the formal proof and their status.}
\label{tab:claims}
\end{table}

\subsection{The build}
The formal rank equality and everything it depends on were built from source on a single machine with Lean~4 \cite{Lean4} and Mathlib \cite{Mathlib} at the versions fixed by the repository \cite{OAI-LEAN}, at commit \texttt{25d68c07}, with the official build options. The set of constants on which the main theorem depends was computed twice, by traversal inside the Lean environment and by parsing an independent export; the two agree once the recursors generated for inductive types and two built-in constants are set aside. \Cref{tab:verification} records the results. We did not run the comparator tool or an independent kernel. Sutherland reports eight successful checks of the same version, consisting of an export of the statement, a run of the comparator, two comparisons of exports and four independent kernels \cite{Sutherland-BSD}; the version, the tool versions, the module counts and the exit codes in his logs agree with our build.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Item & Result\\
\midrule
Toolchain & Lean v4.34.1, Mathlib commit \texttt{d13f23b7}\\
Modules built & $14{,}694$ modules of the proof and one module stating the theorem; exit code $0$\\
Unproved placeholders (\lean{sorry}) in the proof & none in the build log\\
Axioms of the rank equality & \lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}\\
Same axioms for & the derivation of the internal Riemann hypothesis, the effective prime number theorem, the existence of modular prices, and two further theorems on the route\\
Dependency closure, by traversal & $470{,}764$ constants\\
Dependency closure, from an independent export & $480{,}278$ declarations; agrees after removing generated recursors and built-ins\\
Axiom \lean{sorryAx} in either closure & absent\\
\bottomrule
\end{tabularx}
\vspace{0.3em}
\caption{Our verification of the formal proof. All entries are machine output.}
\label{tab:verification}
\end{table}

The dependency closure contains none of the four main theorems of OpenAI's formal development of the extended Riemann hypothesis, namely the critical line theorem for Dedekind zeta functions, the Riemann hypothesis, and the two theorems on Hecke and Artin $L$-functions. It contains neither the definition of the Riemann hypothesis in Mathlib nor any constant of the FormalConjectures project. It does contain $795$ other constants of that development, auxiliary definitions and lemmas about prices and the bookkeeping of primes. These are statements about names: they do not exclude equivalent content proved under other names, and \cref{sec:mechanism} shows that such content is in fact proved.

As an audit judgment rather than a machine check, we read the formal statement as the rank equality \eqref{s1:eq:bsd} for every elliptic curve over $\Q$, without evident degeneracy. The judgment presupposes Mathlib's definitions of the $L$-series of an elliptic curve, of its group of rational points and of the order of a meromorphic function at a point.

\subsection{Analytic inputs}
Since the main theorem has no hypotheses and depends only on the standard axioms, the question whether the formal proof assumes input of Riemann-hypothesis strength is about lemmas proved in the closure under other names. We classified the inputs on the route to the internal Riemann hypothesis as in \cref{tab:inputs}. The classification rests on three static checks. The full types of all hypotheses on the route were read. The $3{,}474$ modules in the import closure of the module that produces the effective prime number theorem were scanned for vocabulary of prime distribution and of zeros, and each of the $19$ files that matched was accounted for. A record field that carries a proposition of Riemann-hypothesis strength through later parts of the proof was traced to the only place where such a record is constructed, where it receives the effective prime number theorem already proved.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{6.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Category & Inputs found\\
\midrule
Distribution of primes without a rate & the prime number theorem without a rate, itself derived from the next category\\
Classical analysis proved in the development, assuming no information on zeros inside the critical strip beyond non-vanishing on $\Re s=1$ & the theta-integral construction of the internal zeta functions, the identities of the explicit formula, the absence of zeros outside the strip, the non-vanishing on $\Re s=1$, the absence of real zeros of $\xi_\Q$ (a conclusion about the strip, used only in the test of Landau type)\\
The test of Landau type & a step of inference that produces the output\\
Effective estimates of Riemann-hypothesis strength & none as input\\
Unnamed consequences of the Riemann hypothesis & none found\\
Estimates generated by structures of ATG type & the bookkeeping laws, the budget inequality, the collision savings, the local rules, modular prices, the coarse estimate for packets, the lower bound \eqref{s6:eq:onesided}\\
Re-use of the Riemann hypothesis already proved & the sharp estimate for packets; the effective prime number theorem passed to the rest of the proof\\
\bottomrule
\end{tabularx}
\vspace{0.3em}
\caption{Analytic inputs on the route to the internal Riemann hypothesis.}
\label{tab:inputs}
\end{table}

The following proof bodies were not read: the internals of the gates and of the linear program used for the coarse estimate, the theorem that assembles the inequality \eqref{s6:eq:interface}, the proofs of the test of Landau type and of the explicit formula, the construction of the collision savings, and the $6{,}353$ constants of the part of the development that constructs modular prices. No conclusion is drawn about them, and the fourth statement of \cref{tab:claims} is asserted only within this scope.

\FloatBarrier
\bibliographystyle{amsplain-doi}
{\raggedright
\bibliography{references}\par}

\end{document}